\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A weight-window tradeoff for max-pooling readouts: deciding whether the largest degree is odd needs and attains weight 2 to the power Theta(n/c) with windows of at most c vertices, 41 sqrt(n) <= c <= n/2},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem*{remark*}{Remark}

\newcommand{\MO}{\mathrm{MAXODD}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ch}{\operatorname{ch}}

\title{A weight--window tradeoff for max-pooling readouts:\\ deciding whether the largest degree is odd\\ needs and attains weight $2^{\Theta(n/c)}$\\ with windows of at most $c$ vertices, $41\sqrt n\le c\le n/2$}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A max-pooling readout on $n$-vertex graphs takes a weighted vote of functions of $\max_{v\in S}\deg v$ over vertex sets $S$ (windows) and compares it with a threshold; its weight is the total absolute vote divided by the margin. For windows of at most $c$ vertices, the least weight of a readout deciding whether the largest degree is odd is $2^{\Theta(n/c)}$ whenever $41\sqrt n\le c\le n/2$, with explicit constants. So the weight is polynomial in $n$ exactly when $c=\Omega(n/\log n)$. The upper bound uses linear-programming duality and a theorem of Borwein, Erd\'elyi and K\'os on power series with bounded coefficients; the lower bound plants a Borwein--Erd\'elyi polynomial in random degree sequences. With windows of one fixed size, the weight for this rule is polynomial only when $c\ge n/2-O(\log n)$. We also give explicit readouts of weight $2^{O((n/c)\log^2(n/c))}$ for every function $\rho(\Delta(G))$ of the largest degree, $\rho\colon\{0,\dots,n-1\}\to\{0,1\}$, when $\lceil6(n/c)\ln^2(64n/c)\rceil\le c\le n/2$.
\end{abstract}

\section{Introduction}

Let $G$ be a simple graph on the vertex set $[n]=\{1,\dots,n\}$, with degrees $d_v=\deg_G v$ and largest degree $\Delta(G)$. A \emph{max-pool unit} is a function
\[
g(G)=\bigl[\max_{v\in S}d_v\in A\bigr]
\]
for a nonempty \emph{window} $S\subseteq[n]$ and a set $A\subseteq\{0,\dots,n-1\}$; here $[P]$ is $1$ if the statement $P$ holds and $0$ otherwise. The \emph{size} of the unit is $|S|$. A \emph{max-pooling readout} is $F(G)=[\sum_{i=1}^N w_ig_i(G)>\theta]$ with max-pool units $g_i$ and real $w_i,\theta$. It computes $f$ with margin $\mu>0$ if $\sum_iw_ig_i(G)-\theta\ge\mu$ whenever $f(G)=1$ and $\le-\mu$ whenever $f(G)=0$, for every graph $G$ on $[n]$. Its \emph{weight} is $W=\sum_i|w_i|/\mu$, which does not change when all $w_i$, $\theta$ and $\mu$ are scaled together. We write $W_{\le c}(f)$ (respectively $W_{=c}(f)$) for the least weight over readouts computing $f$ whose windows all have size at most $c$ (respectively exactly $c$). The number $N$ of units is not restricted. The rule studied is
\[
\MO(G)=[\Delta(G)\text{ is odd}],
\]
and more generally $f_\rho(G)=\rho(\Delta(G))$ for a rule $\rho\colon\{0,\dots,n-1\}\to\{0,1\}$. $\MO$ changes value at every $D$ with $1\le D\le n-1$, the most changes a rule can have; for windows of one size $c$ with $2\le c\le n/2$ and $n\ge5$, Theorem~\ref{thm:curve} below bounds the least weight below by a power of $(n-c)/c$ and above by $n^2$ times a power of $(n-c+1)/c$, with exponents that count the changes of the rule, and $\MO$ is the max-pooling counterpart of the function ODD-MAX-BIT (see Related bounds). With the single window $S=[n]$, the unit $[\max_{v\in S}d_v\text{ is odd}]$ with weight $w_1=1$ and threshold $\theta=1/2$ computes $\MO$ with margin $1/2$ and weight $2$; it is the bound $c$ on the window size that makes the weight grow. Readouts of this kind resemble the last layer of a graph neural network that pools a node feature (here the degree) by maximum and combines the pooled values linearly; the weight measures the precision such a layer needs.

\begin{theorem}\label{thm:main}
For every $n\ge6{,}724$ and every integer $c$ with $41\sqrt n\le c\le n/2$,
\[
2^{n/(32\,c)}\;\le\;W_{\le c}(\MO)\;\le\;2^{1357\,n/c}.
\]
The lower bound holds for every $n\ge64$ and every $c$ with $2\sqrt n/e^2\le c\le n/2$. The upper bound is achieved by some readout whose units are $[\max_{v\in S}d_v\text{ is odd}]$, and this readout is correct on every vector $d\in\{0,\dots,n-1\}^n$, not only on degree sequences.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:main} covers readouts whose units are arbitrary functions $[\max_{v\in S}d_v\in A]$ of the largest degree in a window, with any number of units and any real weights. By Theorem~\ref{thm:main}, readouts with windows of size at most $c(n)$ and weight $n^{O(1)}$ exist if and only if $c(n)=\Omega(n/\log n)$. The readout of the upper bound exists by linear-programming duality and is not explicit; Theorem~\ref{thm:explicit} gives explicit ones with exponent $O((n/c)\log^2(n/c))$ when $\lceil6(n/c)\ln^2(64n/c)\rceil\le c\le n/2$. This does not give lower bounds for readouts whose units see more of a window than its largest degree (for example all its degrees, or the edges inside it), nor for threshold circuits on the adjacency matrix.

For windows of a single size, the least weight is governed by the number of changes of the rule. For a rule $\rho$ write $\ch(\rho;a,b)=\#\{D:a<D\le b,\ \rho(D)\ne\rho(D-1)\}$ for its number of changes on $[a,b]$.

\begin{theorem}\label{thm:curve}
For every $n\ge5$, every $2\le c\le n-1$ and every non-constant rule $\rho$,
\[
\Bigl(\frac{n-c}{c}\Bigr)^{\ch(\rho;1,n-1)}\le W_{=c}(f_\rho)\le
\begin{cases} n^2\bigl(\frac{n-c+1}{c}\bigr)^{\ch(\rho;0,n-1)}\frac{n-c+1}{c}, & 2\,c\le n,\\[3pt] \frac{2n}{2\,c-n}, & 2\,c>n.\end{cases}
\]
For $\MO$ and $2\le c\le n/2$ the two bounds differ by a factor at most $e^2n^4$. At $c=\lceil n/2\rceil-k$ with $1\le k\le n/4$, $W_{=c}(\MO)$ is at least $e^{2k}$ for even $n$ and at least $e^{2k-1}$ for odd $n$, and at most $4n^2e^{8k+4}$; so $W_{=c}(\MO)$ is polynomial in $n$ if and only if $c\ge n/2-O(\log n)$. For $n$ divisible by $3$ and $c=n/3$, $W_{=c}(\MO)\ge2^{n-2}$.
\end{theorem}

The lower bound does not count a change of $\rho$ at $D=1$: its proof uses, for each counted change at $D$, a graph with one vertex of degree $D$ and all other degrees equal to some $D'$ with $1\le D'<D$ (one of them $D'-1$ when parity requires it), and for $D=1$ no such $D'$ exists.

\begin{theorem}\label{thm:explicit}
Let $n\ge2$, let $\rho$ be any rule, and let $j,t\ge1$ be integers with $t\le n/2$ and $\cosh\bigl(\tfrac{2}{\sqrt3}\,j\sqrt{t/n}\bigr)\ge4(j+1)$. Then an explicit readout with units $[\rho(\max_{v\in S}d_v)=1]$ on windows of all sizes $1,\dots,\min(jt,n)$ computes $f_\rho$ on every vector in $\{0,\dots,n-1\}^n$ with weight at most $4(5+2\sqrt6)^j<4\cdot9.9^j$. Consequently, if $r=n/c\ge2$ and $c\ge\lceil6r\ln^2(64r)\rceil$, then $W_{\le c}(f_\rho)\le4\cdot9.9^{\lceil6r\ln^2(64r)\rceil}$, a bound that depends on $n/c$ only.
\end{theorem}

\paragraph{Idea of the proofs.} By linear-programming duality, if $\delta^*>0$ then some readout whose units are $[\max_{v\in S}d_v\text{ is odd}]$ has weight at most $2/\delta^*$, where $\delta^*$ is the least value of $\max_{s\le c}|\E\gamma(n-M_s)|$ over sequences $\gamma\in[-1,1]^n$ with $\gamma(0)=1$, and $M_s$ is the largest element of a uniformly random $s$-subset of $[n]$ (Lemmas~\ref{lem:tele} and~\ref{lem:dual}). If the laws of $n-M_s$ were replaced by geometric weights $\zeta^i$, $\delta^*$ would become the least supremum on an interval $[1-a,1)$, with $a=\Theta(c/n)$, of the absolute value of a power series with coefficients in $[-1,1]$ and constant term $1$, which is $e^{-\Theta(1/a)}$ by a theorem of Borwein, Erd\'elyi and K\'os~\cite[Thm.~3.5]{BEK99}. Both halves of Theorem~\ref{thm:main} transfer this fact to the window laws. For the upper bound, a Poisson mixture of the window laws approximates $\zeta^i$ near $1$, with a remainder at most the Poisson tail $\Pr(U\ge c)$ (Lemma~\ref{lem:kernel}), and an explicit form of the Borwein--Erd\'elyi--K\'os bound applies (Lemma~\ref{lem:bek}). Theorem~\ref{thm:delta} combines them: if $\max_{s\le c}|\E\gamma(n-M_s)|=\delta$, Lemma~\ref{lem:kernel} bounds $|\Gamma(\zeta)|$, where $\Gamma(\zeta)=\sum_i\gamma(i)\zeta^i$, by $\frac{16r}3\delta+n\Pr(U\ge c)$ on $I=[1-a,1-3a/4]$, with $r=n/c$ and $a=1/(4r)$, while Lemma~\ref{lem:bek} gives a point of $I$ where $|\Gamma|\ge e^{-234.6/a}$; for $c\ge41\sqrt n$ the Poisson tail term is at most half of this, so $\delta\ge\frac3{32r}e^{-938.4r}$. For the lower bound, the partial sums of the coefficients of the polynomial $L_m(x)=1+\sum_{k=1}^m\lambda_kx^{k^2}$ of Lemma~\ref{lem:F}, which has a zero of order at least $m$ at $x=1$, with $m\approx n/(2e^2\,c)$, give a $\gamma$ whose mean at the largest element of a random window is zero conditional on the window meeting fewer than $m$ of the top $m^2$ positions (Lemma~\ref{lem:F}), and geometric tails on alternating parities turn it into two laws of degree sequences, one with odd and one with even largest degree, such that for every window of at most $c$ vertices the laws of its largest degree under the two differ in total variation by at most $e^{-\Omega(n/c)}$ (the quantity $\varepsilon_s$ of Lemma~\ref{lem:pairs}; Lemmas~\ref{lem:pairs}, \ref{lem:geo}, Theorem~\ref{thm:low}). For one window size, a graph with one vertex of degree $D$ and all others of degree $D'$ with $1\le D'<D$ (one of them of degree $D'-1$ when parity requires it) shows that each change of the rule on $[1,n-1]$ costs a factor $(n-c)/c$ (Theorem~\ref{thm:curve}).

\paragraph{Credit.} Two laws on $\{0,1\}^n$ are $(k,\delta)$-wise indistinguishable if their marginals on every set of $k$ coordinates are within total variation distance $\delta$. Bogdanov and Williamson proved that there is an absolute constant $C>0$ such that for $5\sqrt n\le k\le n/2$ the probability gap $\Pr(\mathrm{OR}_n(X)=1)-\Pr(\mathrm{OR}_n(Y)=1)$ is at most $1/3$ for every $(k,\delta)$-wise indistinguishable pair $X,Y$ with $\delta\le2^{-Cn/k}$ and at least $2/3$ for some $(k,2^{-\Omega(n/k)})$-wise indistinguishable pair~\cite[Thms.~1, 2]{BW17}; Theorem~\ref{thm:main} is the analog of this for units that see the largest entry of a window. The conditioning in Lemma~\ref{lem:F}(iii) and Theorem~\ref{thm:low} on how many of the top positions a window meets is their padding argument~\cite[Lemma~10]{BW17}, which plants a sample of $n$ bits at $n$ random coordinates out of $N\ge n$ and sets the others to $0$, so that a set of $K$ coordinates meets $Kn/N$ of them on average; it is generalized by Huang and Viola~\cite[Lemma~5.1]{HV}; Theorem~\ref{thm:explicit} uses Chebyshev polynomials of a power, the form used for $\mathrm{OR}$ in~\cite[Sect.~2.2]{BW17}. The weights of Lemma~\ref{lem:F} are the coefficients of $L_m(x)=1+\sum_{k=1}^m\lambda_kx^{k^2}$ from an exercise in~\cite[Sect.~3.4, E.9\,b, p.~138]{BE95} credited in part to K\'os; they reappear in the proof of~\cite[Thm.~2.5]{BEK99}. Lemma~\ref{lem:bek} is~\cite[Thm.~5.1]{BEK99} on a short interval with their proof made explicit; they leave the constants unspecified, as does~\cite[Cor.~3.2]{BE97} on arcs of the circle. Lemma~\ref{lem:graphic}(a) is~\cite[Thm.~6]{ZZ92} in the form of~\cite[Thm.~2]{CM13}.

\paragraph{Related bounds.} The degree--weight form of the $\mathrm{OR}_n$ tradeoff, degree $O(k)$ and weight $2^{O(n/k)}$ for $k\ge\sqrt n$ at constant error, tight, is attributed to Bogdanov and Williamson by Huang and Viola~\cite[p.~1]{HV}, who add the dependence on the error~\cite[Thms.~1.1, 1.2]{HV}; here a polynomial approximates $\mathrm{OR}_n$ with error $\varepsilon$ if it is within $\varepsilon$ of $\mathrm{OR}_n$ at every point of $\{-1,1\}^n$, and its weight is the sum of the absolute values of its coefficients. For ODD-MAX-BIT on $k$ bits (is the highest-indexed $1$ at an odd position?), polynomial threshold functions of degree $d$ with integer coefficients need weight (the sum of the absolute values of the coefficients) $2^{\Omega(k/d^2)}$ by a theorem of Beigel~\cite{Bei94}, which a construction of Klivans and Servedio shows essentially tight for $d\le k^{1/3}$ (both as stated in~\cite[pp.~14.2--14.3]{STT12}), and weight $2^{\Omega(\sqrt{k/d})}$ for $d=o(k/\log^2k)$~\cite[Thm.~7]{STT12}. These bit-level results do not apply to max-pool units. To our knowledge, Theorems~\ref{thm:main}--\ref{thm:explicit} are new. What they add to~\cite{BW17} is the case of units that read the largest of many degree levels in a window. The bounds for $\mathrm{OR}$ do not give Theorem~\ref{thm:main} by restriction: on degree sequences with values in $\{D,D+1\}$, $\MO$ is the $\mathrm{OR}$ or the $\mathrm{NOR}$ of the bits $[d_v=D+1]$, and windows of size $1$ already compute it there with weight $2n$. The lower bound therefore uses degree sequences with many levels, built with Lemma~\ref{lem:geo}.

\paragraph{Outline.} Section~\ref{sec:prelim} collects three tools: Lemma~\ref{lem:pairs}, which turns two laws on degree sequences into a lower bound on the weight; Lemma~\ref{lem:tele}, a formula for the vote of a readout that gives every window of the same size the same weight; and Lemma~\ref{lem:graphic} on degree sequences. Section~\ref{sec:upper} proves the upper bound of Theorem~\ref{thm:main}, Section~\ref{sec:explicit} proves Theorem~\ref{thm:explicit}, and Section~\ref{sec:lower} proves the lower bound of Theorem~\ref{thm:main}. Appendix~\ref{app:bek} proves Lemma~\ref{lem:bek}, and Appendix~\ref{sec:curve} proves Theorem~\ref{thm:curve}.

\section{Preliminaries}\label{sec:prelim}

Throughout, $M_s$ denotes the largest element of a uniformly random $s$-subset of $[n]$, so $\Pr(M_s=x)=\binom{x-1}{s-1}/\binom ns$ and $\Pr(M_s\le z)=b_s(z):=\binom zs/\binom ns$ for integers $0\le z\le n$. For $i\in\{0,\dots,n-1\}$ put
\[
w_s(i):=\Pr(M_s=n-i)=\binom{n-1-i}{s-1}\Big/\binom ns .
\]
For a vector $d\in\{0,\dots,n-1\}^n$ let $\Delta=\max_vd_v$ and $z_D=\#\{v:d_v\le D\}$; then $z_0\le\dots\le z_{\Delta-1}\le n-1$ and $z_D=n$ for $D\ge\Delta$. The probability that a uniformly random window $S$ of size $s$ has $\max_Sd\le D$ is $b_s(z_D)$.

\begin{lemma}[two laws]\label{lem:pairs}
Let a max-pooling readout with windows of size at most $c$ compute a function $f$ of the degree sequence with margin $\mu$ and weights $w_i$. Let $\nu_0,\nu_1$ be laws on degree sequences of $n$-vertex graphs, invariant under permutations of $[n]$, with $f=b$ on the support of $\nu_b$. For $s\le c$ let $L^b_s$ be the law of $\max_{v\in S}d_v$ under $\nu_b$ for a fixed window $S$ of size $s$, and $\varepsilon_s=\max_{A}|L^1_s(A)-L^0_s(A)|$, the maximum over all $A\subseteq\{0,\dots,n-1\}$ (the total variation distance between $L^1_s$ and $L^0_s$). Then $\sum_i|w_i|/\mu\ge2/\max_{s\le c}\varepsilon_s$.
\end{lemma}

\begin{proof}
By invariance $L^b_s$ does not depend on which window of size $s$ is fixed. Every degree sequence in the supports is realized by a graph, on which the readout is correct. Taking expectations under $\nu_1$ and $\nu_0$ and subtracting gives $\sum_iw_i(\E_1g_i-\E_0g_i)\ge2\mu$, and $|\E_1g_i-\E_0g_i|=|L^1_{|S_i|}(A_i)-L^0_{|S_i|}(A_i)|\le\max_s\varepsilon_s$.
\end{proof}

Lemma~\ref{lem:tele} treats readouts in which every window of size $s$ gets the same weight. It writes their vote $T(d)$ through the counts $z_D$ and bounds the signed vote $\sigma(\Delta)T(d)$ from below; Sections~\ref{sec:upper} and~\ref{sec:explicit} build readouts of this form, and the last sentence of the lemma turns a lower bound on $\sigma(\Delta)T$ into a margin.

\begin{lemma}[telescoping]\label{lem:tele}
Let $\rho$ be a rule, $\sigma=2\rho-1$ on $\{0,\dots,n-1\}$, $\sigma(n):=0$ and $\omega_D=\sigma(D)-\sigma(D+1)$ (so $\omega_{n-1}=\sigma(n-1)$). For reals $\beta_0,\dots,\beta_c$ put $h(z)=\sum_{s=0}^c\beta_sb_s(z)$ and, for $d\in\{0,\dots,n-1\}^n$,
\[
T(d)=\beta_0\sigma(0)+\sum_{s=1}^c\beta_s\,\E_{|S|=s}\,\sigma\bigl(\max_{v\in S}d_v\bigr),
\]
the expectation over a uniformly random window of size $s$. Then $T(d)=\sum_{D=0}^{n-1}\omega_Dh(z_D)$, and
\begin{enumerate}[(a)]
\item $\sigma(\Delta)T(d)\ge h(n)-2\max_{0\le y\le n-1}|h(y)|-\sum_{y=1}^{n-1}|h(y)-h(y-1)|$;
\item if $\rho(D)=D\bmod2$ and $\beta_0=0$, then $\sigma(\Delta)T(d)=h(n)+2\sum_{D<\Delta}(-1)^{\Delta-D}h(z_D)\ge h(n)-2\sum_{y=1}^{n-1}\bigl(h(y)-h(y-1)\bigr)^+$.
\end{enumerate}
The readout with units $[\rho(\max_Sd)=1]$, weight $2\beta_s/\binom ns$ on every window of size $s\ge1$ and threshold $\sum_{s\ge1}\beta_s-\beta_0\sigma(0)$ outputs $[T(d)>0]$ and has total absolute weight $\sum_i|w_i|=2\sum_{s\ge1}|\beta_s|$.
\end{lemma}

\begin{proof}
Since $\sigma(y)=\sum_{D=y}^{n-1}\omega_D$, we have $\E_{|S|=s}\sigma(\max_Sd)=\sum_D\omega_Db_s(z_D)$, and $\beta_0\sigma(0)=\sum_D\omega_D\beta_0\,b_0(z_D)$ as $b_0\equiv1$; this gives the identity. The terms with $D\ge\Delta$ add up to $\sigma(\Delta)h(n)$. If $\Delta=0$ there are no other terms, so $\sigma(\Delta)T(d)=h(n)$ and (a) and (b) hold; let $\Delta\ge1$. By summation by parts,
\[
\sum_{D<\Delta}\omega_Dh(z_D)=\sigma(0)h(z_0)-\sigma(\Delta)h(z_{\Delta-1})+\sum_{1\le D<\Delta}\sigma(D)\bigl(h(z_D)-h(z_{D-1})\bigr),
\]
whose absolute value is at most $2\max|h|$ plus the total variation of $h$ on $\{0,\dots,n-1\}$, since $z$ is nondecreasing there; this is (a). For parity, $\omega_D=2\sigma(D)$ for $D\le n-2$, which gives the identity in (b). The alternating sum $h(z_{\Delta-1})-h(z_{\Delta-2})+\cdots$ splits into differences $h(z_D)-h(z_{D-1})$ over disjoint intervals and possibly a last term $h(z_0)=h(z_0)-h(0)$, as $h(0)=0$ when $\beta_0=0$; each is at most the upward variation of $h$ on its interval. The last sentence follows from $\sigma=2[\rho=1]-1$.
\end{proof}

\begin{lemma}[graphicity]\label{lem:graphic}
Let $n\ge1$ and let $d_1\ge\dots\ge d_n\ge0$ be integers with even sum.
\begin{enumerate}[(a)]
\item If $b\le d_i\le a$ for all $i$, with $b\ge1$ and $(a+b+1)^2\le4bn$, then $d$ is a degree sequence. In particular this holds if $n\ge7$ and all $d_i\in[\lceil n/4\rceil,\lfloor n/2\rfloor]$.
\item If all $d_i\in\{r,r+1\}$ with $r\ge0$ and $r+1\le n-1$, then $d$ is a degree sequence.
\end{enumerate}
\end{lemma}

\begin{proof}
By the Erd\H{o}s--Gallai theorem~\cite{EG60} it suffices that $\sum_{i\le k}d_i\le k(k-1)+\sum_{i>k}\min(d_i,k)$ for every $k$. (a) Since $4\,b(a+1)\le(a+b+1)^2\le4bn$, we have $a\le n-1$. For $k\le b$ the right side is $k(n-1)\ge ka$. For $k>b$ it is at least $k(k-1)+(n-k)b$, and $ka\le k(k-1)+(n-k)b$ because the quadratic $k^2-(a+b+1)k+nb$ has discriminant $(a+b+1)^2-4nb\le0$. For the special case, $(\lfloor n/2\rfloor+\lceil n/4\rceil+1)^2\le(3n/4+7/4)^2\le n^2\le4\lceil n/4\rceil n$ for $n\ge7$. (b) For $k\le r$ the right side is $k(n-1)\ge k(r+1)$; for $k\ge r+2$ it is at least $k(k-1)\ge k(r+1)$. For $k=r+1$ it is at least $(r+1)r+(n-r-1)r\ge(r+1)^2$ when $r\ge1$ and $n\ge r+3$. If $r=0$ the sequence is that of a matching; if $n=r+2$, the complementary degrees $n-1-d_i\in\{0,1\}$ have even sum and form a matching, whose complement realizes $d$.
\end{proof}

\section{The upper bound}\label{sec:upper}

\begin{lemma}[duality]\label{lem:dual}
Let $1\le c\le n$ and
\[
\delta^*=\min_\gamma\ \max_{1\le s\le c}\Bigl|\sum_{i=0}^{n-1}\gamma(i)w_s(i)\Bigr|,
\]
the minimum over $\gamma\colon\{0,\dots,n-1\}\to[-1,1]$ with $\gamma(0)=1$. If $\delta^*>0$, a readout with units $[\max_{v\in S}d_v\text{ odd}]$ on windows of sizes $1,\dots,c$ computes $\MO$ on every $d\in\{0,\dots,n-1\}^n$ with weight at most $2/\delta^*$.
\end{lemma}

\begin{proof}
Take $\rho(D)=D\bmod2$, $\beta_0=0$ and $\beta=(\beta_1,\dots,\beta_c)$ in Lemma~\ref{lem:tele}, so $h=\sum_{s=1}^c\beta_sb_s$ and $h(0)=0$. Put $\varphi(i)=h(n-i)-h(n-i-1)=\sum_s\beta_sw_s(i)$ for $0\le i\le n-1$ (Pascal's rule). Then $h(n)=\sum_i\varphi(i)$, and since $h(y)-h(y-1)=\varphi(n-y)$, the bound $h(n)-2\sum_{y=1}^{n-1}(h(y)-h(y-1))^+$ of Lemma~\ref{lem:tele}(b) equals $\sum_i\varphi(i)-2\sum_{i\ge1}\varphi(i)^+$, that is
\[
\psi(\beta):=\varphi(0)-\sum_{i\ge1}|\varphi(i)|=\min_{\gamma}\sum_i\gamma(i)\varphi(i)=\min_\gamma\sum_s\beta_s\langle\gamma,w_s\rangle,
\]
the minimum over $\gamma$ as in the statement, where $\langle\gamma,w_s\rangle=\sum_{i=0}^{n-1}\gamma(i)w_s(i)=\E\gamma(n-M_s)$. By von Neumann's minimax theorem for the bilinear form $(\beta,\gamma)\mapsto\sum_s\beta_s\langle\gamma,w_s\rangle$ on the compact convex sets $\{\|\beta\|_1\le1\}$ and $\{\gamma\}$,
\[
\max_{\|\beta\|_1\le1}\psi(\beta)=\min_\gamma\max_{\|\beta\|_1\le1}\sum_s\beta_s\langle\gamma,w_s\rangle=\min_\gamma\max_s|\langle\gamma,w_s\rangle|=\delta^*.
\]
Let $\beta$ attain the maximum and replace it by $\beta/\delta^*$. Then $\psi(\beta)\ge1$, so $\sigma(\Delta)T(d)\ge1$ for every $d$, and the readout of Lemma~\ref{lem:tele} has margin at least $1$ and total absolute weight $2\|\beta\|_1\le2/\delta^*$.
\end{proof}

\begin{remark*}
Since $w_s(i)$ is a polynomial of degree $s-1$ in $i$, the kernels $w_1,\dots,w_c$ span the polynomials of degree less than $c$ on $\{0,\dots,n-1\}$. The $k$-th derivative of $\sum_{i<n}\gamma(i)x^i$ at $x=1$ is $\sum_i\gamma(i)\,i(i-1)\cdots(i-k+1)$, and these falling factorials for $0\le k\le c-1$ also span the polynomials of degree less than $c$. So $\delta^*=0$ exactly when some $\sum_{i<n}\gamma(i)x^i$ with $\gamma(0)=1$ and $|\gamma|\le1$ has a zero of order at least $c$ at $x=1$. By~\cite[Thm.~2.4]{BEK99} such a zero has order at most $\lfloor\frac{16}7\sqrt{n-1}\rfloor+4$, so $\delta^*>0$ and Lemma~\ref{lem:dual} gives a finite weight for every $c\ge\lfloor\frac{16}7\sqrt{n-1}\rfloor+5$. Conversely, \cite[Cor.~2.6]{BEK99}, applied with degree $n-1$ to the reversed polynomial $x^{n-1}p_{n-1}(1/x)$, gives $\delta^*=0$ for every $c\le\lfloor\sqrt{n-1}-1\rfloor$, and then Lemma~\ref{lem:dual} says nothing.
\end{remark*}

\begin{lemma}[kernels]\label{lem:kernel}
Let $n\ge2$, $1\le c\le n/2$ an integer, $\zeta\in(0,1)$, and $U$ a Poisson variable with mean $\eta=-(n-1)\ln\zeta$. There are $\kappa_0,\dots,\kappa_{c-1}\ge0$ with $\sum_v\kappa_v\,n/(v+1)\le(1-\zeta^n)/(1-\zeta)$ such that for every $i\in\{0,\dots,n-1\}$
\[
\zeta^i=\sum_{v=0}^{c-1}\kappa_v\frac{n}{v+1}w_{v+1}(i)+\tau(i),\qquad0\le\tau(i)\le\Pr(U\ge c).
\]
\end{lemma}

\begin{proof}
Let $N=n-1$, $j=n-1-i$ and $y=j/N$. Then $\zeta^i=e^{-\eta(1-y)}=\sum_u\Pr(U=u)y^u$. Let $V_u$ be the number of distinct values among $u$ independent uniform draws from $[N]$. Given $V_u=v$ the set of values drawn is a uniform $v$-subset, so $y^u=\Pr(\text{all draws}\le j)=\sum_v\Pr(V_u=v)\binom jv/\binom Nv$, and $\binom jv/\binom Nv=\frac{n}{v+1}w_{v+1}(i)$. Put $\kappa_v=\sum_{u<c}\Pr(U=u)\Pr(V_u=v)$ (only $v\le u\le c-1$ occur) and $\tau(i)=\sum_{u\ge c}\Pr(U=u)y^u\in[0,\Pr(U\ge c)]$. For the weight, let $V=V_U$. A Poisson number of uniform draws on $N$ cells gives independent Poisson counts of mean $\eta/N=-\ln\zeta$ in the cells, so $V$ is binomial with $N$ trials and success probability $1-\zeta$. Hence $\sum_v\kappa_v\frac n{v+1}\le n\,\E\frac1{V+1}=\frac{1-\zeta^n}{1-\zeta}$, by the standard formula for $\E[1/(V+1)]$ of a binomial variable.
\end{proof}

\begin{lemma}[explicit Borwein--Erd\'elyi--K\'os bound]\label{lem:bek}
Let $f$ be analytic on the open unit disc with $|f(z)|\le1/(1-|z|)$ and $|f(0)|=1$, let $a\in(0,1]$ and $I=[1-a,1-3\,a/4]$. Then $\max_I|f|\ge e^{-234.6/a}$.
\end{lemma}

Its proof, which is the proof of~\cite[Thm.~5.1]{BEK99} with explicit constants, is in Appendix~\ref{app:bek}.

\begin{theorem}\label{thm:delta}
For every $n\ge6{,}724$ and every integer $c$ with $41\sqrt n\le c\le n/2$, every $\gamma\colon\{0,\dots,n-1\}\to[-1,1]$ with $|\gamma(0)|=1$ satisfies $\max_{1\le s\le c}|\sum_i\gamma(i)w_s(i)|\ge\frac{3\,c}{32n}e^{-938.4\,n/c}$.
\end{theorem}

\begin{proof}
Let $r=n/c\ge2$, $a=1/(4r)$, $I=[1-a,1-3\,a/4]$, $\delta=\max_{s\le c}|\langle\gamma,w_s\rangle|$ and $\Gamma(\zeta)=\sum_{i<n}\gamma(i)\zeta^i$. For $\zeta\in I$, Lemma~\ref{lem:kernel} gives $\Gamma(\zeta)=\sum_v\kappa_v\frac n{v+1}\langle\gamma,w_{v+1}\rangle+\sum_i\gamma(i)\tau(i)$ with $1\le v+1\le c$; the first sum is at most $\delta(1-\zeta^n)/(1-\zeta)\le\delta/(1-\zeta)\le4\delta/(3a)$ in absolute value because $\zeta\le1-3a/4$, and the second is at most $n\Pr(U\ge c)$. So $|\Gamma(\zeta)|\le4\delta/(3a)+n\Pr(U\ge c)=16r\delta/3+n\Pr(U\ge c)$. Here $\eta\le-n\ln(1-a)=c\,r(-\ln(1-\frac1{4r}))\le2\,c(-\ln\frac78)\le0.267063\,c$, because $r(-\ln(1-\frac1{4r}))=\sum_k4^{-k}/(kr^{k-1})$ decreases in $r$; so, by the Chernoff bound $\Pr(U\ge c)\le e^{-\eta}(e\eta/c)^c=e^{-c\,g(\eta/c)}$ with $g(x)=x-1-\ln x$, which decreases on $(0,1)$, $\Pr(U\ge c)\le e^{-c\,g(0.267063)}\le e^{-0.5873\,c}$. The function $\Gamma$ satisfies the hypotheses of Lemma~\ref{lem:bek}, so some $\zeta\in I$ has $|\Gamma(\zeta)|\ge e^{-234.6/a}=e^{-938.4r}$. It remains to check $ne^{-0.5873\,c}\le\frac12e^{-938.4r}$, that is $0.5873\,c\ge938.4\,n/c+\ln(2n)$; then $\frac{16r}3\delta\ge\frac12e^{-938.4r}$. The left minus the right side increases in real $c\ge41\sqrt n$, so it suffices to check $c=41\sqrt n$: we need $\sqrt n(0.5873\cdot41-938.4/41)\ge\ln(2n)$, which holds if $1.19\ge\ln(2n)/\sqrt n$; the right side decreases in $n\ge4$, and $n\ge4\cdot41^2$ because $41\sqrt n\le n/2$, where it is $\ln(13448)/82<0.12$.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
By Lemma~\ref{lem:dual} and Theorem~\ref{thm:delta}, $W_{\le c}(\MO)\le\frac{64}3re^{938.4r}$ with $r=n/c\ge2$. Since $\ln(\frac{64}3r)/r$ decreases for $r\ge2$, it is at most $\ln(128/3)/2<1.8768$, so $W\le e^{940.28r}\le e^{940.3r}$, and $940.3/\ln2<1357$.
\end{proof}

\section{Explicit readouts}\label{sec:explicit}

We recall Theorem~\ref{thm:explicit}: for $n\ge2$, every rule $\rho$ and all integers $j,t\ge1$ with $t\le n/2$ and $\cosh\bigl(\tfrac{2}{\sqrt3}\,j\sqrt{t/n}\bigr)\ge4(j+1)$, an explicit readout with units $[\rho(\max_{v\in S}d_v)=1]$ on windows of all sizes $1,\dots,\min(jt,n)$ computes $f_\rho$ on every vector in $\{0,\dots,n-1\}^n$ with weight at most $4(5+2\sqrt6)^j$; and if $r=n/c\ge2$ and $c\ge\lceil6r\ln^2(64r)\rceil$, then $W_{\le c}(f_\rho)\le4\cdot9.9^{\lceil6r\ln^2(64r)\rceil}$.

By Lemma~\ref{lem:tele}(a), which holds for every rule $\rho$, it suffices to find $h=\sum_s\beta_sb_s$ with $h(n)=1$ such that $2\max_{0\le y\le n-1}|h(y)|$ plus the total variation of $h$ on $\{0,\dots,n-1\}$ is at most $1/2$; the readout of Lemma~\ref{lem:tele} then has margin at least $1/2$ and total absolute weight $2\sum_{s\ge1}|\beta_s|$. We take $h(z)=Q((z/n)^t)$, where $Q$ is a Chebyshev polynomial rescaled so that $Q(1)=1$ and $|Q|\le1/T_j(\chi)$ on $[0,\alpha]$, with $\alpha$ and $\chi$ as in the proof; the map $z\mapsto(z/n)^t$ sends $\{0,\dots,n-1\}$ into $[0,\alpha]$ and $n$ to $1$.

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
Let $\alpha=(1-1/n)^t\ge(1-1/n)^{n/2}\ge\frac12$, $\chi=2/\alpha-1$, and let $T_j$ be the Chebyshev polynomial. Put $Q(u)=T_j(2u/\alpha-1)/T_j(\chi)$ and $h(z)=Q((z/n)^t)$. Since $z^p=\sum_{v\le p}S(p,v)v!\binom zv$ with Stirling numbers $S(p,v)$ of the second kind,
\[
(z/n)^p=\sum_{v=0}^{\min(p,n)}\Pr(V'_p=v)\,b_v(z),
\]
where $V'_p$ is the number of distinct values among $p$ uniform draws from $[n]$, so $V'_p\le\min(p,n)$; the coefficients are nonnegative, sum to $1$, and vanish at $v=0$ for $p\ge1$. So $h=\sum_{s=0}^{\min(jt,n)}\beta_sb_s$ with $\sum_{s\ge1}|\beta_s|\le\sum_{p\ge1}|q_p|$, where $Q(u)=\sum_pq_pu^p$. All roots of $T_j$ lie in $[-1,1]$, so $T_j(1+w)$ has nonnegative coefficients in $w$, and the coefficients of $T_j(2u/\alpha-1)=(-1)^jT_j(1-2u/\alpha)$ have absolute sum $T_j(1+2/\alpha)\le T_j(5)\le(5+2\sqrt6)^j$. As $T_j(\chi)\ge1$, $\sum_{p\ge1}|q_p|\le(5+2\sqrt6)^j$.

For $0\le z\le n-1$ we have $(z/n)^t\in[0,\alpha]$, so $|h(z)|\le\varepsilon:=1/T_j(\chi)$, and the total variation of $h$ on $\{0,\dots,n-1\}$ is at most that of $Q$ on $[0,\alpha]$, which is $2j\varepsilon$ ($T_j$ is monotone on each of the $j$ intervals between its consecutive extreme points in $[-1,1]$ and moves by $2$ on each); also $h(n)=Q(1)=1$. By Lemma~\ref{lem:tele}(a), $\sigma(\Delta)T\ge1-2(j+1)\varepsilon$. Now $\chi-1=2(1-\alpha)/\alpha\ge2(1-e^{-t/n})\ge t/n$, as $t/n\le1/2$, and $\operatorname{arccosh}(1+v)=\int_0^v\frac{du}{\sqrt{u(u+2)}}\ge\frac2{\sqrt3}\sqrt v$ for $0<v\le1$ (as $u+2\le3$), applied with $v=t/n$; hence $T_j(\chi)=\cosh(j\operatorname{arccosh}\chi)\ge\cosh(\frac2{\sqrt3}j\sqrt{t/n})\ge4(j+1)$, so $\varepsilon\le1/(4(j+1))$ and the margin is at least $1/2$. The weight is at most $2(5+2\sqrt6)^j/(1/2)$.

For the consequence let $\Lambda=\ln(64r)$, $j=\lceil6r\Lambda^2\rceil$ and $t=\lfloor c/j\rfloor\ge c/(2j)$; then $jt\le c$ and $t\le n/2$. We have $\frac2{\sqrt3}j\sqrt{t/n}\ge\frac2{\sqrt3}\sqrt{j/(2r)}\ge2\Lambda$, so $\cosh(\cdot)\ge\frac12(64r)^2=2048r^2$, while $4(j+1)\le24r\Lambda^2+8\le2048r^2$ for $r\ge2$.
\end{proof}

\section{The lower bound}\label{sec:lower}

\begin{lemma}[Borwein--Erd\'elyi weights]\label{lem:F}
Let $m\ge1$ and $p\ge m^2$ be integers, $\lambda_0=1$ and $\lambda_k=2(-1)^k\binom{2m}{m+k}/\binom{2m}m$ for $k\ge1$. For $x\in[p]$ put $\gamma(x)=\sum_{k=0}^{\min(m,\lfloor\sqrt{p-x}\rfloor)}\lambda_k$, and let $M'_s$ be the largest element of a uniform $s$-subset of $[p]$.
\begin{enumerate}[(i)]
\item If $t=\lfloor\sqrt{p-x}\rfloor<m$ then $\gamma(x)=(-1)^t\binom{2m-1}{m+t}/\binom{2m-1}{m}$; if $x\le p-m^2$ then $\gamma(x)=0$. So $\gamma(p)=1$, $|\gamma|\le1$, $|\gamma|$ does not increase as $x$ decreases, and, if $m\ge2$, wherever $\gamma(x)\gamma(x-1)<0$ we have $|\gamma(x)|\ge\frac{m+1}{m-1}|\gamma(x-1)|$.
\item $\E\gamma(M'_s)=0$ for $1\le s\le m-1$.
\item $|\E\gamma(M'_s)|\le\binom{m^2}m\binom{p-m}{s-m}/\binom ps\le(ems/p)^m$ for every $1\le s\le p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) From $\sum_{j\le i}(-1)^j\binom Nj=(-1)^i\binom{N-1}i$ one gets $\sum_{k=-t}^t(-1)^k\binom{2m}{m+k}=2(-1)^t\binom{2m-1}{m+t}$, and $\binom{2m}m=2\binom{2m-1}m$; for $t=m$ the full alternating sum vanishes. For $0\le t\le m-2$ the ratio of consecutive block values is $\binom{2m-1}{m+t}/\binom{2m-1}{m+t+1}=\frac{m+t+1}{m-t-1}$. (ii) $\gamma(M'_s)=\sum_{k\le m}\lambda_k[M'_s\le p-k^2]$, so $\E\gamma(M'_s)=\sum_{k=0}^m\lambda_k\binom{p-k^2}s/\binom ps=\binom{2m}m^{-1}\sum_{k=-m}^m(-1)^k\binom{2m}{m+k}B(k)$ with $B(k)=\binom{p-k^2}{s}/\binom ps$, a polynomial of degree $2s<2m$ in $k$ (valid as $p-k^2\ge0$). A $2m$-th finite difference kills it. (iii) Let $H=\{p-m^2+1,\dots,p\}$, the top $m^2$ positions. If the random set misses $H$ then $\gamma(M'_s)=0$. Given that it meets $H$ in $i$ positions, these form a uniform $i$-subset of $H$, and $\gamma$ on $H$ is the function of (ii) for $p'=m^2$; so the conditional expectation vanishes for $1\le i\le m-1$. Hence, with the falling factorial $(s)_m=s(s-1)\cdots(s-m+1)$, $|\E\gamma(M'_s)|\le\Pr(i\ge m)\le\binom{m^2}m\frac{(s)_m}{(p)_m}\le(em)^m(s/p)^m$.
\end{proof}

The identity in (ii) is the statement that $L_m(x)=\sum_k\lambda_kx^{k^2}$ has a zero of order at least $m$ at $x=1$~\cite{BE95,BEK99}: it says $\sum_k\lambda_kk^{2l}=0$ for $l<m$. For example, for $m=2$ and $p\ge4$: $\lambda_1=-4/3$ and $\lambda_2=1/3$, so $L_2(x)=1-\frac43x+\frac13x^4=\frac13(1-x)^2(x^2+2x+3)$ has a zero of order $2$ at $x=1$; then $\gamma(p)=1$, $\gamma(x)=-1/3$ for $p-3\le x\le p-1$ and $\gamma(x)=0$ for $x\le p-4$; at the sign change $|\gamma(p)|=3|\gamma(p-1)|=\frac{m+1}{m-1}|\gamma(p-1)|$, and $\E\gamma(M'_1)=(1+3\cdot(-\frac13))/p=0$, as (ii) states for $s=m-1=1$.

In Theorem~\ref{thm:low}, the law $\pi^b_x$ of Lemma~\ref{lem:geo} below is the law of the extra degree $\ell_x$ of the two vertices of pair $x$ in world $b$ ($b=1$: the largest degree is odd; $b=0$: it is even). The stochastic order lets the levels be coupled so that $\ell_1\le\dots\le\ell_p$, so the largest degree in a window is decided by the highest pair the window meets (for odd $n$, a window may meet no pair and hold only the one unpaired vertex, whose degree has no extra part); $\pi^b_p$ is supported on numbers of parity $b$, so the largest degree overall has parity $b$; and at pair $x$ the two worlds differ by $\gamma(x)$ times one fixed signed measure $\varsigma$, up to $e_x(\delta_{2J+1}-\delta_{2J})$ with $0\le e_x\le2q^{2J}$. Geometric laws on the odd and on the even numbers are used because their tails differ by a factor between $1$ and $R$, which absorbs a sign change of $\gamma$, where $|\gamma(x)|\ge R|\gamma(x-1)|$.

\begin{lemma}[geometric tails]\label{lem:geo}
Let $p\ge1$, $R>1$ and $\gamma\colon[p]\to[-1,1]$ with $\gamma(p)=1$, $|\gamma(x-1)|\le|\gamma(x)|$, and $|\gamma(x)|\ge R|\gamma(x-1)|$ whenever $\gamma(x)\gamma(x-1)<0$. Let $q^2=1/R$ and let $J\ge1$ be an integer. Then there are laws $\pi^b_x$ ($b\in\{0,1\}$, $x\in[p]$) on $\{0,\dots,2J+1\}$ with: $\pi^b_1\le\pi^b_2\le\dots\le\pi^b_p$ in the stochastic order; $\pi^b_p$ supported on numbers of parity $b$; and
\[
\pi^1_x-\pi^0_x=\gamma(x)\,\varsigma+e_x(\delta_{2J+1}-\delta_{2J}),\qquad0\le e_x\le2q^{2J},
\]
where $\varsigma=\pi^1_p-\pi^0_p$ and $\delta_k$ denotes the unit point mass at $k$.
\end{lemma}

\begin{proof}
Let $P_1(2l+1)=P_0(2l)=(1-q^2)q^{2l}$ for $l\ge0$, with tails $\bar F_b(\ell)=P_b((\ell,\infty))$: $\bar F_1(2l)=q^{2l}$, $\bar F_1(2l+1)=\bar F_0(2l)=\bar F_0(2l+1)=q^{2l+2}$, so $\bar F_0\le\bar F_1\le R\bar F_0$. For $x$ with $\alpha=|\gamma(x)|$ put $\pi^b_x=\alpha P_b+(1-\alpha)\delta_0$ if $\gamma(x)\ge0$ and $\pi^b_x=\alpha P_{1-b}+(1-\alpha)\delta_0$ if $\gamma(x)<0$, and cap with $\phi_1(\ell)=\min(\ell,2J+1)$ for $b=1$ and $\phi_0(\ell)=\min(\ell,2J)$ for $b=0$. Tails at $\ell\ge0$ are $\alpha\bar F_{s}(\ell)$ with $s=b$ if $\gamma(x)\ge0$ and $s=1-b$ otherwise; going from $x$ to $x-1$ they do not increase, by $|\gamma(x-1)|\le|\gamma(x)|$ without a sign change and by $\bar F_{1-s}\le R\bar F_s$ with a sign change. Monotone caps keep the order, and $\phi_b$ maps numbers of parity $b$ to numbers of parity $b$. For a law $\nu$ write $(\phi)_*\nu$ for the law of $\phi(\ell)$ when $\ell$ has law $\nu$; then $(\phi_1)_*\nu-(\phi_0)_*\nu=\nu([2J+1,\infty))(\delta_{2J+1}-\delta_{2J})$. Since $\gamma(p)=1$, $\varsigma=(\phi_1)_*P_1-(\phi_0)_*P_0$, and the parts $(1-\alpha)\delta_0$ cancel in $\pi^1_x-\pi^0_x$ because $\phi_b(0)=0$. If $\gamma(x)\ge0$ the difference is exactly $\gamma(x)\varsigma$. If $\gamma(x)<0$ it is $|\gamma(x)|\bigl((\phi_1)_*P_0-(\phi_0)_*P_1\bigr)$; the identity with $\nu=P_0$ and with $\nu=P_1$ turns this into $\gamma(x)\varsigma+|\gamma(x)|\bigl(\bar F_0(2J)+\bar F_1(2J)\bigr)(\delta_{2J+1}-\delta_{2J})$, and $\bar F_0(2J)+\bar F_1(2J)=q^{2J}(1+q^2)$.
\end{proof}

For example, for $J=1$ and $R=3$ (so $q^2=1/3$), the capped laws are $(\phi_1)_*P_1=\frac23\delta_1+\frac13\delta_3$ and $(\phi_0)_*P_0=\frac23\delta_0+\frac13\delta_2$, so $\varsigma=\frac23(\delta_1-\delta_0)+\frac13(\delta_3-\delta_2)$. For $\gamma(x)=-1/3$, $\pi^1_x=\frac13\bigl(\frac23\delta_0+\frac29\delta_2+\frac19\delta_3\bigr)+\frac23\delta_0$ and $\pi^0_x=\frac13\bigl(\frac23\delta_1+\frac13\delta_2\bigr)+\frac23\delta_0$, and $\pi^1_x-\pi^0_x=\gamma(x)\varsigma+\frac4{27}(\delta_3-\delta_2)$, where $\frac4{27}=|\gamma(x)|q^2(1+q^2)\le2q^2$.

\begin{theorem}\label{thm:low}
Let $n\ge64$, $p=\lfloor n/2\rfloor$, and let $m\ge2$, $J\ge1$ be integers with $m^2\le p$ and $2J+2\le\lfloor n/2\rfloor-\lceil n/4\rceil$. Then for every $c\ge1$
\[
W_{\le c}(\MO)\ge2\Big/\Bigl(\bigl(emc/p\bigr)^m+2\bigl(\tfrac{m-1}{m+1}\bigr)^J\Bigr).
\]
\end{theorem}

\begin{proof}
Split $[n]$ into $p$ pairs of vertices and, if $n$ is odd, one extra vertex (giving both vertices of a pair the same degree keeps the degree sum even). Apply Lemma~\ref{lem:geo} to $\gamma$ of Lemma~\ref{lem:F} on $p$ positions with $R=\frac{m+1}{m-1}$. Couple the laws $\pi^b_1\le\dots\le\pi^b_p$ by quantiles to a law of nondecreasing level vectors $(\ell_1,\dots,\ell_p)$. Choose an even $D_0$ with $\lceil n/4\rceil\le D_0\le\lfloor n/2\rfloor-2J-1$. Give both vertices of pair $x$ degree $D_0+\ell_x$ and the extra vertex degree $D_0$, then apply a uniformly random permutation of $[n]$; call the result $\nu_b$. Every sample has entries in $[\lceil n/4\rceil,\lfloor n/2\rfloor]$ and even sum, so it is a degree sequence by Lemma~\ref{lem:graphic}(a); its largest entry $D_0+\ell_p$ has parity $b$.

For a window $S$ of size $s\le c$ let $x_S$ be the highest pair position it meets. Then $\max_Sd=D_0+\ell_{x_S}$ (and $D_0$ if $S$ meets no pair), so $L^1_s-L^0_s$ is the shift by $D_0$ of $\E[\gamma(x_S)]\varsigma+\bar e(\delta_{2J+1}-\delta_{2J})$ with $0\le\bar e\le2q^{2J}$, where $\gamma(\text{none}):=0$ (the random permutation is independent of the levels and has the same law under $\nu_0$ and $\nu_1$, so $x_S$ has the same law in both, and given $x_S=x$ the largest degree in $S$ is $D_0+\ell_x$ with $\ell_x$ of law $\pi^b_x$). Let $S'$ be $S$ without the extra vertex, a uniform subset of the $2p$ paired vertices of size $s'\le s$, and let $\Pi$ be the set of the top $m^2$ pairs that $S$ meets. If $\Pi=\emptyset$ then $\gamma(x_S)=0$. Given $|\Pi|=i$, $\Pi$ is a uniform $i$-subset of the top $m^2$ pairs and $x_S=\max\Pi$, so by Lemma~\ref{lem:F}(ii) for $p'=m^2$ the conditional expectation vanishes when $1\le i\le m-1$. If $i\ge m$ then $S'$ contains at least $m$ of the $2m^2$ top vertices, which has probability at most $\binom{2m^2}m(s'/2p)^m\le(ems/p)^m$. Since $|\varsigma(A)|\le1$ for every set $A$, the first term contributes at most $|\E\gamma(x_S)|$ to $\varepsilon_s$. Hence $\varepsilon_s\le(emc/p)^m+2q^{2J}$ with $q^2=\frac{m-1}{m+1}$, and Lemma~\ref{lem:pairs} gives the claim.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Let $r=n/c$. Every readout computing a non-constant function with margin $\mu$ has $\sum|w_i|\ge2\mu$, so $W\ge2\ge2^{r/32}$ when $r\le32$. Let $r>32$ and $m=\lfloor p/(e^2\,c)\rfloor$. Since $p\ge\frac{63}{128}n$ for $n\ge64$, $p/c\ge15.75\ge2e^2$ and $m\ge2$. As $c\ge2\sqrt n/e^2$, $m\le\sqrt n/4$, so $m^2\le n/16\le p$; with $J=m(m+1)/2$ (an integer), $2J+2=m^2+m+2\le n/16+\sqrt n/4+2\le n/4-5/4\le\lfloor n/2\rfloor-\lceil n/4\rceil$ for $n\ge64$. Now $(emc/p)^m\le e^{-m}$ and $(\frac{m-1}{m+1})^J\le e^{-2J/m}\le e^{-m-1}$, using $\ln\frac{m+1}{m-1}\ge\frac2m$. Theorem~\ref{thm:low} gives $W\ge2e^m/(1+2/e)\ge1.15e^m$. Finally $m\ge\frac{n-1}{2e^2\,c}-1\ge\frac{r}{2e^2}-\frac1{32}-1$ because $c\ge16/e^2$, so $W\ge0.41e^{0.0676r}$, which is at least $2^{r/32}$ at $r=32$ and grows faster.
\end{proof}

For $c<2\sqrt n/e^2$ the same bound with $c$ replaced by $\lceil2\sqrt n/e^2\rceil$ gives $W_{\le c}(\MO)\ge2^{\Omega(\sqrt n)}$.

\appendix
\section{Proof of the explicit bound for power series}\label{app:bek}

\begin{proof}[Proof of Lemma~\ref{lem:bek}]
This is the proof of~\cite[Thm.~5.1]{BEK99} with explicit constants. Plan: (1)~with $x_0=1-7\,a/8$, the map $\Phi(z)=\frac a{16}(z+z^{-1})+x_0$ sends the circles $|z|=1,2,4$ onto $I$ and two ellipses $\tilde E$ and $E$, whose closed regions lie in the open unit disc; Hadamard's three circles theorem bounds $\max_I|f|$ below by $(\max_{\tilde E}|f|)^2/\max_E|f|$, and the hypothesis $|f(z)|\le1/(1-|z|)$ bounds $\max_E|f|$ above, so it suffices to bound $\max_{\tilde E}|f|$ below. (2)~A map $g_0$ sends the closed unit disc into the open unit disc, a short arc of the unit circle around $1$ into the region bounded by $\tilde E$, and every other point $e^{it}$ of the unit circle to a point where $|f|\le\pi^2/t^2$. (3)~The product $g$ of $f\circ g_0$ over $2k$ rotations has $|g(0)|=1$, so $|g|\ge1$ somewhere on the unit circle; there one factor has its argument in the short arc and the others are bounded by~(2), which bounds $\max_{\tilde E}|f|$ below. (4)~The rest is arithmetic with $k=\lceil17\pi/(2\,a)\rceil$.

The map $\Phi$ sends $|z|=1,2,4$ onto $I$ and the ellipses $\tilde E$ and $E$ with center $x_0$ and semi-axes $(5\,a/32,3\,a/32)$ and $(17\,a/64,15\,a/64)$. Hadamard's three circles theorem gives $(\max_{\tilde E}|f|)^2\le\max_I|f|\cdot\max_E|f|$~\cite[Cor.~5.2]{BEK99}. On $E$, $|z|^2=x_0^2+B^2+2\,x_0Au+(A^2-B^2)u^2$ with $A=17\,a/64$, $B=15\,a/64$, $u\in[-1,1]$; its $u$-derivative is at least $2\,a[(1-7\,a/8)\frac{17}{64}-\frac a{64}]>0$, so $|z|\le1-39\,a/64$ on $E$ and $\max_E|f|\le64/(39\,a)$.

Let $g_0(z)=x_0(z+z^2)/2$. Then $g_0(0)=0$ and $|g_0|\le x_0<1$ on the closed disc. For $|t|\le a/17$, $|\mathrm{Im}\,g_0(e^{it})|\le3|t|/2$ and $x_0-5t^2/4\le\mathrm{Re}\,g_0(e^{it})\le x_0$, so $g_0(e^{it})$ lies inside $\tilde E$: the horizontal offset $5t^2/4\le5a^2/1156$ is at most $8a/289$ times the semi-axis $5a/32$, the vertical offset $3|t|/2\le3a/34$ is at most $16/17$ times the semi-axis $3a/32$, and $(8\,a/289)^2+(16/17)^2<1$; the closed region bounded by $\tilde E$ lies in the open disc, so by the maximum principle $|f(g_0(e^{it}))|\le\max_{\tilde E}|f|$. For $0<|t|\le\pi$, $|g_0(e^{it})|\le|\cos(t/2)|\le1-t^2/\pi^2$, so $|f(g_0(e^{it}))|\le\pi^2/t^2$. Let $k=\lceil17\pi/(2\,a)\rceil$, $\xi=e^{\pi i/k}$ and $g(z)=\prod_{j=0}^{2k-1}f(g_0(\xi^jz))$, so $|g(0)|=1$. For $|z|=1$ the $2k$ arguments $\xi^jz$ have angular distances $s+\pi j/k$ ($0\le j\le k-1$) and $\pi j'/k-s$ ($1\le j'\le k$) from $1$, with $0\le s\le\pi/(2k)\le a/17$. The factor at distance $s$ is at most $\max_{\tilde E}|f|$, the others at most $k^2/j^2$ and $k^2/(j'-\frac12)^2$. Using $k!\ge(k/e)^k$ and $\prod_{i=1}^{k-1}(i+\frac12)\ge k!/\sqrt k$, their product is at most $4k\,e^{4k}$. By the maximum principle $1\le\max_{\tilde E}|f|\cdot4ke^{4k}$, hence
\[
\max_I|f|\ge\frac{39\,a}{64}\cdot\frac{e^{-8k}}{16k^2}.
\]
Finally $k\le27.71/a$, $e^{-8k}\ge e^{-8\cdot17\pi/(2\,a)-8}$, $39e^{-8}/(64\cdot16\cdot27.71^2)\ge1.66\cdot10^{-8}\ge e^{-17.92/a}$ and $a^3\ge e^{-3/a}$, which give $\max_I|f|\ge e^{-(213.63+17.92+3)/a}\ge e^{-234.6/a}$.
\end{proof}

\section{Proof of the bounds for windows of one size}\label{sec:curve}

We recall Theorem~\ref{thm:curve}: for every $n\ge5$, every integer $c$ with $2\le c\le n-1$ and every non-constant rule $\rho$, $W_{=c}(f_\rho)\ge((n-c)/c)^{\ch(\rho;1,n-1)}$, and $W_{=c}(f_\rho)$ is at most $n^2\bigl(\frac{n-c+1}{c}\bigr)^{\ch(\rho;0,n-1)}\frac{n-c+1}{c}$ if $2\,c\le n$ and at most $\frac{2n}{2\,c-n}$ if $2\,c>n$. For $\MO$ and $2\le c\le n/2$ the two bounds differ by a factor at most $e^2n^4$; at $c=\lceil n/2\rceil-k$ with $1\le k\le n/4$, $W_{=c}(\MO)$ is at least $e^{2k}$ for even $n$, at least $e^{2k-1}$ for odd $n$, and at most $4n^2e^{8k+4}$; and for $n$ divisible by $3$ and $c=n/3$, $W_{=c}(\MO)\ge2^{n-2}$.

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
\emph{Upper bound.} Let $S_1,\dots,S_n$ be the cyclic intervals $\{i,\dots,i+c-1\}$ modulo $n$, and $\sigma=2\rho-1$. A vertex of degree $\Delta$ lies in exactly $c$ of them, and these see the maximum $\Delta$. If $2\,c>n$, the units $[\rho(\max_{S_i}d)=1]$ with $T=\sum_i(2[\rho(\max_{S_i}d)=1]-1)$ give margin $\sigma(\Delta)T\ge c-(n-c)=2\,c-n$ with total absolute weight $2n$, so weight at most $2n/(2\,c-n)$. If $2\,c\le n$, let $K=(n-c+1)/c\ge1$ and $T=\sum_{i,D}\sigma(D)K^{\ch(\rho;0,D)}[\max_{S_i}d=D]$: an interval whose maximum is $D$ votes $\sigma(D)$ with strength $K^{\ch(\rho;0,D)}$, so the intervals that see the true maximum $\Delta$ outvote those that see a lower value on the wrong side of a change of $\rho$. An interval with maximum $D$ votes wrongly only if $\sigma(D)\ne\sigma(\Delta)$; then $D<\Delta$ and $\rho$ changes at some point of $(D,\Delta]$, so $\ch(\rho;0,D)\le\ch(\rho;0,\Delta)-1$ and its vote has size at most $K^{\ch(\rho;0,\Delta)-1}$. At least $c$ intervals contain a vertex of degree $\Delta$, and each adds $K^{\ch(\rho;0,\Delta)}$ to $\sigma(\Delta)T$, while each of the at most $n-c$ other intervals subtracts at most $K^{\ch(\rho;0,\Delta)-1}$; hence $\sigma(\Delta)T\ge K^{\ch(\rho;0,\Delta)}(c-(n-c)/K)\ge c/(n-c+1)$, and the total absolute weight is at most $n^2K^{\ch(\rho;0,n-1)}$.

\emph{Lower bound.} Let a readout with windows of size exactly $c$ compute $f_\rho$ with margin $1$. Averaging it over all permutations of $[n]$ keeps $\theta$ and the margin, since $f_\rho$ is invariant, and gives $T(G)=\E_{|S|=c}\psi(\max_Sd)$ with $\psi(D)=\sum_iw_i[D\in A_i]$, so $\max\psi-\min\psi\le\sum_i|w_i|$. Put $u(D)=\sigma(D)(\psi(D)-\theta)$. For $1\le D\le n-1$ let $R_D$ be a graph with all degrees $D$ except at most one of degree $D-1$, and for $1\le D'<D\le n-1$ let $G_{D,D'}$ have one vertex $t$ of degree $D$ and all others of degree $D'$, except at most one of degree $D'-1$ (the exceptions fix the parity of the degree sum). Both exist: $R_D$ by Lemma~\ref{lem:graphic}(b); for $G_{D,D'}$ join $t$ to a set $A$ of $D$ vertices and realize on the other $n-1$ vertices degrees $D'-1$ on $A$ and $D'$ off $A$, lowering one of them by $1$ if the sum is odd (off $A$ if $D<n-1$, otherwise in $A$, where $D'\ge2$ then), by Lemma~\ref{lem:graphic}(b) with $n-1$ vertices and largest value at most $n-2$. Since $c\ge2$, every $c$-set in $R_D$ has maximum $D$, and a $c$-set in $G_{D,D'}$ has maximum $D$ if it contains $t$ and $D'$ otherwise. Let $a_0=1$ and let $a_1<\dots<a_k$, $k=\ch(\rho;1,n-1)$, be the points where $\rho$ changes. From $R_1$, $u(a_0)\ge1$. From $G_{a_l,a_{l-1}}$, where $\sigma(a_l)=-\sigma(a_{l-1})$,
\[
\tfrac cnu(a_l)-\bigl(1-\tfrac cn\bigr)u(a_{l-1})\ge1,\qquad\text{so}\qquad u(a_l)\ge\tfrac{n-c}c\,u(a_{l-1})+\tfrac nc .
\]
By induction $u(a_k)\ge((n-c)/c)^k$, and $\sum|w_i|\ge|\psi(a_k)-\psi(a_{k-1})|=u(a_k)+u(a_{k-1})$ (for $k=0$ the bound $1$ is trivial).

\emph{$\MO$.} Here $\ch(\rho;1,n-1)=n-2$ and $\ch(\rho;0,n-1)=n-1$; the ratio of the bounds is at most $n^2(\frac{n-c+1}{n-c})^{n-2}(\frac{n-c+1}c)^2\le e^2n^4$ for $2\le c\le n/2$. At $c=\lceil n/2\rceil-k$ put $k'=k$ for even $n$ and $k'=k-\frac12$ for odd $n$; then $\frac{n-c}c=\frac{n/2+k'}{n/2-k'}$, and $\ln\frac{1+x}{1-x}\ge2x$ gives $W\ge e^{4k'(n-2)/n}\ge e^{2k'}$. For the upper bound, $K\le1+\frac{2k+1}{n/2-k}$, so $K^{n-1}\le e^{8k+4}$, and $\frac{n-c+1}c\le4$. For $3\mid n$ and $c=n/3$ the lower bound is $2^{n-2}$.
\end{proof}

\section*{AI use statement}
AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models (Claude Opus 5.5 and Claude Sonnet 5.5) working through Claude Code. Separate instances of Claude Opus 5.5 re-derived every proof and recomputed the constants with their own programs; errors they found were corrected. A separate Claude Opus 5.5 instance made a blind referee read of this note, and its repairs were applied. An OpenAI model, run through the Codex command-line tool, read a pre-publication draft; every item it raised was re-derived, and each one found to be an error was repaired. A Google Gemini model read the near-final note as a referee; each point it raised was checked at its line, and none was an error in a statement or a proof. These checks are not peer review. Claude Opus 5.5 drafted this text.

\end{document}